\documentclass[11pt,a4paper]{article}
\usepackage[left=23mm,right=23mm,top=20mm,bottom=20mm]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs,longtable,array,calc,xcolor}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \DeclareUnicodeCharacter{00B7}{\textperiodcentered}
\else
  \usepackage{fontspec}
\fi
\usepackage{hyperref}
\definecolor{linkink}{HTML}{16536B}
\hypersetup{unicode=true,colorlinks=true,urlcolor=linkink,linkcolor=linkink,
 pdfauthor={Qiwei Zhang},pdftitle={Energy minimization for five points on the sphere},pdfsubject={A counterexample to the triangular bipyramid and square pyramid conjecture, and a unique ground state at mixing weight 1/3}}
\graphicspath{{../figures/}{figures/}}
\ifPDFTeX
  
\fi
\begin{document}
{\raggedright\fontsize{24}{28}\selectfont\bfseries Energy minimization for five points on the sphere\par}
\vspace{0.4em}
{\raggedright\fontsize{13}{16}\selectfont A counterexample to the triangular bipyramid and square pyramid conjecture, and a unique ground state at mixing weight 1/3\par}
\vspace{0.4em}
{\large Qiwei Zhang\par}
\vspace{0.25em}
{\small Research manuscript · 30 November 2026\par}
\vspace{0.3em}
\section{Abstract}\label{abstract}

An explicit five-point configuration on the unit sphere has lower energy than the triangular bipyramid and every square pyramid for a mixture of inverse powers with exponents 10 and 64 and weight \(w\in[3/10,2/5]\). This refutes the conjecture that every completely monotonic repulsion has a minimizer of one of those two types. At \(w=1/3\), the unique ground state up to rotation and relabeling consists of a pole and two opposite-azimuth pairs at distinct depths below the equator. For Gaussian or Riesz mixtures with steepness parameters \(p\le K\) tending to infinity, the limiting minimum has three regimes governed by \(K/p^2\). At equal weights, as a function of the critical ratio \(c=\lim K/p^2\), the limiting energy has a first-order transition at \(c_*\approx 0.1277363\). Below \(c_*\) the minimizer has equal finite depths. Above \(c_*\) one scaled depth diverges and the other tends to zero along minimizing sequences.

\section{The conjecture and the counterexample}\label{the-conjecture-and-the-counterexample}

Ballinger, Blekherman, Cohn, Giansiracusa, Kelly and Schürmann conjectured that for every completely monotonic potential of squared chord distance, either a triangular bipyramid or a square pyramid attains the minimum for five points on \(S^2\). Cohn restated it as Conjecture 3.1 in his 2010 ICM survey. \href{https://arxiv.org/pdf/math/0611451v1}{Original statement} · \href{https://arxiv.org/pdf/1003.3053}{Cohn, p.~2429}

For unit vectors \(v_i\), write \(g_{ij}=v_i\cdot v_j\) and \(s_{ij}=2(1-g_{ij})\). The energy is \(\sum_{i<j}V(s_{ij})\). Complete monotonicity means \((-1)^jV^{(j)}(s)\ge0\) for all \(s>0\) and integers \(j\ge0\).

\textbf{Theorem 1.} Let \(X_0\) consist of the north pole and the four points \[
(\pm\sqrt{1-x^2},0,-x),\qquad(0,\pm\sqrt{1-y^2},-y),\qquad
x=1/50,\quad y=1/5 .
\] For \(V_w(s)=(2/s)^{10}+w(2/s)^{64}\) and every \(w\in[3/10,2/5]\), the energy of \(X_0\) is more than \(3/1000\) below that of any five-point configuration containing an antipodal pair or an inscribed square. Thus neither a triangular bipyramid nor a square pyramid minimizes the energy.

Each pair lies below the equator, with the two pairs oriented at right angles in azimuth. Deepening one pair lowers its two pole interactions. Keeping the other pair shallow limits the four cross-pair interactions, whose inner products all equal \(xy\).

\noindent\begin{minipage}{\linewidth}
\textbf{Table 1.} Energies at \(w=1/3\). The last row gives a certified lower bound.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
Five-particle configuration & Energy \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Unique global minimizer (Theorem 1a) & \(8.037909620208753\ldots\) \\
Rational trial of Theorem 1 & \(8.040675755040\ldots\) \\
Regular triangular bipyramid & \(8.053001152252\ldots\) \\
Any square pyramid, any height & \(>8.076638281408\) \\
\end{longtable}
}
\end{minipage}\par

\section{Exact finite certificate}\label{exact-finite-certificate}

The construction uses a moderate inverse power and a steeper one. An earlier witness used a hard exponent of \(10^6\). The choice 10 and 64 gives the witness above, whose comparison with the full square-pyramid family can be certified by a single quadratic lower bound. Earlier witness (companion file \texttt{SECOND-WITNESS.md})

Put \(f(t)=V_w(2(1-t))\) and denote the energy of the displayed configuration with variable depths by \(P(x,y)\). Direct dot products give \[
P(x,y)=2f(-x)+2f(-y)+4f(xy)+f(2x^2-1)+f(2y^2-1).
\] The identity \((-1)^j(d/ds)^js^{-n}=(n)_j s^{-n-j}\), where \((n)_j\) is the rising factorial, shows that \(V_w\) is completely monotonic on \(s>0\).

The triangular bipyramid has energy \(P(0,1/2)\). Its six pole-to-equator products are zero, and its other four products are \(-1,-1/2,-1/2,-1/2\). If two of the five points are \(\pm u\), convexity gives \(f(u\cdot v)+f(-u\cdot v)\ge2f(0)\) for each remaining \(v\). The sum of the three remaining mutual products is at least \(-3/2\) by the squared norm of the sum of those vectors. Jensen's inequality and monotonicity give the bipyramid energy as a lower bound for any configuration with an antipodal pair.

The energy of a right square pyramid at signed base depth \(r\in(-1,1)\) is \(S(r)=P(r,r)\). For an oblique apex \(a\) and a square centered at \(z n\), the average of the four apex products is \(z(a\cdot n)\ge-|z|\). Convexity and monotonicity bound their energy contribution below by \(4f(-|z|)\), attained at the farther pole. A lower bound for \(S\) therefore applies to every five-point set containing an inscribed square.

Set \(w_{10}=1\), \(w_{64}=w\), and \(d_n=4+2^{1-n}\). The opposite-base products give \[
S(r)=\sum_{n\in\{10,64\}}w_n\big[4(1+r)^{-n}+d_n(1-r^2)^{-n}\big].
\] Take \(h=1/15\) and put \[
A=\sum_{n\in\{10,64\}}4w_n n(1+h)^{-n-1},\quad
B=\sum_{n\in\{10,64\}}w_n d_n n(1-h^2)^{-n-1}.
\] Apply the supporting line of \(v^{-n}\) separately to \(1+r\) and \(1-r^2\), at \(1+h\) and \(1-h^2\). Completing the square proves the following bound over the whole height interval: \[
S(r)\ \ge\ S(h)-A(r-h)+B(r^2-h^2)
\ \ge\ L(w):=S(h)-\frac{(A-2Bh)^2}{4B}.
\] \textbf{Table 2.} Strict rational lower bounds on the differences from the witness energy \(P(1/50,1/5)\), obtained by cross-multiplying positive denominators.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(w\) & Bipyramid minus witness & \(L(w)\) minus witness \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(3/10\) & \(>3/1000\) & \(>43/1000\) \\
\(1/3\) & \(>12/1000\) & \(>35/1000\) \\
\(2/5\) & \(>30/1000\) & \(>3/1000\) \\
\end{longtable}
}

For a fixed comparison configuration, the energy gap above \(X_0\) is affine in \(w\). Table 2 bounds this gap strictly above \(3/1000\) at both endpoints, using \(S(r)\ge L(w)\) for every square-pyramid height. At an intermediate weight the gap is a convex combination of the two endpoint gaps, so the bound holds for every comparison configuration throughout the interval. Rational certificate (companion file \texttt{code/certificate.py}) · Lean verification (companion file \texttt{verification/README.md})

\section{The unique ground state at finite exponents}\label{the-unique-ground-state-at-finite-exponents}

\textbf{Theorem 1a (fixed mixture).} Fix \(w=1/3\) and exponents 10 and 64 in Theorem 1. There is exactly one minimizing five-point set up to rotation and relabeling. With one point at the north pole, its other four points are \[
(\pm\sqrt{1-a^2},0,-a),\qquad(0,\pm\sqrt{1-b^2},-b).
\] The ordered depths are \(a=0.01773635988441848\ldots\) and \(b=0.20153980794536047\ldots\). The minimum \(E_{\min}=P(a,b)\) satisfies \[
E_-<E_{\min}<E_-+10^{-30},\qquad E_-=8.037909620208753130129515052715.
\] The depths are the unique solution of the rational system \[
D(a,b)=D(b,a)=0,\qquad
D(x,y)=-2f'(-x)+4y f'(xy)+4x f'(2x^2-1).
\] in the rectangle \(0.01773635988<a<0.01773635989\), \(0.20153980794<b<0.20153980795\).

\textbf{Search domain.} At \(w=1/3\), a rational trial gives \(P(0.0177363598844,0.2015398079454)<U\), where \(U=8.037909621<f(1/20)\). Energy diverges at collisions, so the minimum is attained on the compact sublevel \(E\le U\). Positivity of the pair energies and monotonicity of \(f\) imply that all ten inner products in this sublevel are strictly below \(1/20\). An affine dependence among the five vectors gives two disjoint convex combinations with a common value whose squared norm is less than \(1/20\), by taking their inner product. Each support has at least two points and one has exactly two. The midpoint of the longest chord then has norm \(u<\sqrt{1/20}\). Use its endpoints as anchors \((u,0,\pm\sqrt{1-u^2})\). The other three points have heights \(|z_i|<0.29\). Their projected directions give three angles, indexed using the common vertex of the two shortest cyclic gaps. Together with \(u\) they give four planar parameters. Rational trial bound (companion file \texttt{lean/FiniteTrial.lean})

\textbf{Interval exclusion.} Convexity of \(f''\) gives \[
f(v+d)+f(v-d)\ge 2f(v)+f''(v)d^2
\] Applying supporting lines to the other terms gives a quadratic lower bound in the three independent heights on each planar box. Bisection of the four-dimensional domain produces 148,333 terminal boxes. Integer interval arithmetic proves energy greater than \(U\) in 147,839 boxes and rules out 297 by the inner-product or longest-chord constraints. The remaining 197 boxes lie inside one convex core box. Global bounds and interval replay (companion file \texttt{finite/README.md})

\textbf{Equality and uniqueness in the core.} Let \(E_{\rm planar}\) denote the energy with the three heights set to zero. Let \(B,C\) be the deviations of the two adjacent gaps from \(\pi/2\), \(t\) the displacement of their common vertex, and \(\theta=(B+C)/2\). The core estimates give \[
E\ge E_{\rm planar}+100\sum_i z_i^2\ge P(u,\sin\theta)+100\sum_i z_i^2.
\] The second inequality centers the angles. With \(e=t+(B-C)/2\), two mixed arguments are \(u\sin(\theta\pm e)\). Their mean differs from \(u\sin\theta\) by \(u\sin\theta(1-\cos e)\) in absolute value. The quadratic term from their half-difference \(u\cos\theta\sin e\) compensates for this shift. The other angle-dependent terms make the bound strict away from \(t=0\) and \(B=C\).

The Hessian of \(P\) is positive definite on four rectangles covering the remaining depth domain, so the isolated stationary point is the unique minimum there. Equality in the full energy requires \((u,\sin\theta)=(a,b)\), all \(z_i=0\), and the centered angles. The resulting configuration has a mirror symmetry, so its orthogonal orbit is also a single orbit under proper rotations and relabeling. An independent computation reduces the problem to perpendicular pairs at unequal depths and checks 6,299 rational rectangles, enclosing the same energy. Independent reduction (companion file \texttt{finite/independent/README.md})

\section{Ground-state energies at two repulsive scales}\label{ground-state-energies-at-two-repulsive-scales}

For two interactions with steepness parameters \(p\le K\), depths of order \(1/p\) keep the slow pole interactions of order one. The four cross-pair inner products are then of order \(1/p^2\), so the fast interaction across pairs depends on \(K/p^2\).

Let each interaction \(H_t\) independently be either \(H_t(g)=\exp(tg)\) or \(H_t(g)=(1-g)^{-t}\). The first is proportional to a Gaussian of squared chord distance, and the second is a normalized Riesz potential. Both equal one on orthogonal pairs. Write the global minimum as \[
M(p,K;w)=\min_{X\subset S^2,\ |X|=5}\sum_{i<j}\big[H_p(g_{ij})+wH_K(g_{ij})\big].
\] Assume \(p\to\infty\), \(K\ge p\) and fixed \(w>0\). The infimum over distinct configurations is attained for all sufficiently large \(K\). Indeed, the north pole and an equatorial square have only nonpositive correlations, so their energy is at most \(B=10(1+w)\). Both hard kernels satisfy \(H_K(g)\ge e^{Kg}\) for \(g<1\). All configurations in the energy sublevel \(E\le B\) therefore satisfy \(g_{ij}\le\log(B/w)/K<1\) for sufficiently large \(K\). The closed set of sphere configurations obeying this uniform separation is compact, both kernels are continuous there, and it contains the trial configuration.

\textbf{Theorem 2.} The following limits hold for all four choices of the two kernels. \[
\lim M(p,K;w)=
\begin{cases}
4+4w,&K/p^2\to0,\\[2pt]
4+\displaystyle\inf_{a,b\ge0}\big[2e^{-a}+2e^{-b}+4w e^{c ab}\big],&K/p^2\to c\in(0,\infty),\\[2pt]
6+4w,&K/p^2\to\infty.
\end{cases}
\] For \(K/p^2\to\infty\) the optimum over the two originally proposed families tends to \(\min(6+6w,8+4w)\). At \(w=1\) the global minimum tends to 10, and the minimum over those families tends to 12. All asymptotically minimizing configurations in this regime converge up to congruence to an equatorial square and one pole. At the slow scale, one base pair retreats from the pole and one remains in contact at leading order. The finite-scale asymmetry survives in the energy even though the limiting shape has fourfold symmetry.

At the critical scale, setting \(u=ab\) reduces the infimum to a one-variable problem. The limiting energy is \(6+4w\) whenever \(2wc\ge1\). Appendix A gives the exact threshold and an example with two finite, unequal optimal depths. Its kernel substitution also covers the normalized polynomial kernel \((1+g)^t\). \hyperref[appendix-a]{Appendix A}

\textbf{Mixtures of soft interactions.} When \(K/p^2\to\infty\), the slow term may be any positive mixture of the two kernel types with steepness supported on \([a_K,b_K]\), where \(a_K\to\infty\), \(b_K/\sqrt K\to0\), and total mass tends to \(m>0\). The same six contacts cost \(1-o(1)\) across the slow band, and the recovery construction gives the matching bound uniformly. The global minimum tends to \(6m+4w\), with a strict gap to the two conjectured families.

\subsection{The equal-weight transition}\label{the-equal-weight-transition}

At equal weights the optimum is \(\min\{J(c),10\}\), where \(J(c)=4+\min_{s\ge0}(4e^{-s}+4e^{cs^2})\). The branches cross at \(c_*=0.1277363012\ldots\). Below \(c_*\) the minimum is attained at equal finite depths. Above \(c_*\) minimizing sequences have one depth diverging and the product of the depths tending to zero. The left slope at the crossing is approximately \(5.7294\), and the right slope is zero. Figure 1 compares the critical limit with the two conjectured families. \hyperref[theorem-3-equal-weight-transition]{Theorem 3 in Appendix B}

\noindent\begin{minipage}{\linewidth}
\begin{center}
\includegraphics[width=\linewidth]{five_point_crossover.pdf}
\end{center}
{\small \textbf{Figure 1.} The left panel shows the witness of Theorem 1. The right panel compares the critical limit at \(w=1\) with the square-pyramid optimum and the bipyramid energy in the limit. The curves are numerical evaluations. Plot and numerical checks (companion file \texttt{figures/plot\_crossover.py})\par}
\end{minipage}\par

\section{Relation to earlier results}\label{relation-to-earlier-results}

Schwartz proved the Coulomb five-electron case and later established a bifurcation for \emph{individual} Riesz powers. His reductions include two unequal latitudes and selected combinations of auxiliary polynomial potentials. Bondarenko, Hardin and Saff identified the square-pyramid limit and the coefficient four, with unordered pairs, for the large-exponent single Riesz potential. Zlatanov obtained the corresponding single-Gaussian coefficient using a communication problem. \href{https://doi.org/10.1080/10586458.2013.766570}{Schwartz, five electrons} · \href{https://arxiv.org/abs/2301.05090}{Schwartz, phase transition} · \href{https://arxiv.org/html/1212.6211}{Bondarenko, Hardin and Saff} · \href{https://arxiv.org/html/2608.25805v1}{Zlatanov, Thm. 5}

Kryvonos, Liehr and Taylor used a positive mixture of repulsions and varied the heights of opposite pairs to disprove the eight-point square-antiprism conjecture in 2026. In the five-point construction, changing the height of an opposite pair also changes its interaction with the pole. The product \(xy\) couples the two pairs and appears again, after rescaling, in the critical variational problem. \href{https://arxiv.org/html/2609.22077v1}{Eight-point paper, §8} · Research record (companion file \texttt{RESEARCH\_LOG.md})

\section{Reproducibility and use of AI}\label{reproducibility-and-use-of-ai}

Lean 4.24.0 checked \texttt{FiveFiniteNative.classification}, the formal statement of Theorem 1a. The theorem gives the global energy bound for every configuration of five distinct unit vectors and characterizes equality up to proper rotation and relabeling. The check verifies the complete subdivision certificate with \texttt{native\_decide} and relies on Lean's compiler for that computation. The full kernel-only check of \texttt{FiveFiniteGlobal.classification} remains to be done. Verification record (companion file \texttt{verification/finite-native.json}) · Kernel-only replay guide (companion file \texttt{verification/finite-kernel.md})

OpenAI Codex assisted with the literature search, construction of candidates, derivation and drafting of proofs, generation of the verification programs and figures, and execution of the checks. The author takes responsibility for the accuracy and integrity of the manuscript, including material prepared with AI assistance.

\section{Appendix A. Proof of the two-scale limit}\label{appendix-a}

Let \(X=(x_1,\ldots,x_5)\in(S^2)^5\), \(g_{ij}=x_i\cdot x_j\), and \(E_t(X)=\sum_{i<j}\exp(tg_{ij})\). All pairs are unordered. Suppose \(p\to\infty\), \(K/p^2\to c\in(0,\infty)\), and \(w>0\) is fixed. Then

\[
\lim\min_X\{E_p(X)+wE_K(X)\}
=4+\inf_{a,b\ge0}\{2e^{-a}+2e^{-b}+4w e^{cab}\}. \tag{1}
\]

If \(2wc\ge1\), the right-hand side equals \(6+4w\). In this parameter range the limiting energy is strictly below the limiting minimum over the triangular bipyramid and the entire square-pyramid family.

\subsection{Compactness and the two possible contact structures}\label{compactness-and-the-two-possible-contact-structures}

A bounded-energy sequence satisfies \(g_{ij}\le\epsilon=C/K\) for a fixed \(C>0\). Pass to a subsequence on which all five points converge. Their limiting Gram matrix has unit diagonal and nonpositive off-diagonal entries. The five lifted vectors \((x_i,1)\) in \(\mathbb R^4\) have a nontrivial dependence with coefficients summing to zero. The positive and negative supports give two expressions for the same vector \(v\) with positive weights. Taking the scalar product of the two expressions gives \(\|v\|^2\le0\), since the supports are disjoint. Each support thus has a strictly positive dependence and contains at least two indices. At least one has size two, giving an antipodal pair by unit length. Each other point is perpendicular to this pair by the two opposite scalar-product inequalities. The other support is either a triple whose positive coefficients place zero inside its planar triangle, giving type \((2,3)\), or another antipodal pair with an orthogonal singleton left over, giving type \((2,2,1)\). Coordinate proof and formal classification (companion file \texttt{verification/gram-classification.md})

For type \((2,3)\), let \(h n\) be the perpendicular foot of the origin on the affine plane of the three points \(y_1,y_2,y_3\) along the sequence, where the unit normal \(n\) is oriented consistently. The foot has positive barycentric coordinates \(\lambda_j\) bounded below uniformly by continuity from the limiting nondegenerate triangle. Both pair points \(x_\pm\) satisfy \(h\langle x_\pm,n\rangle\le\epsilon\) by barycentric averaging, and \(\langle x_\pm,n\rangle\) converge to opposite signs of modulus one. Thus \(|h|=O(\epsilon)\). In either row, \(\sum_j\lambda_j\langle x_\pm,y_j\rangle\ge-O(\epsilon)\) and all three inner products are \(\le\epsilon\), so all six are \(O(\epsilon)\). They each contribute \(1+o(1)\) to \(E_p\).

For the hard energy put \(U=(x_++x_-)/2=o(1)\). By Jensen first over signs and then over the triangle,

\[
\sum_{\pm,j}e^{K\langle x_\pm,y_j\rangle}
\ge 2\sum_j e^{K\langle U,y_j\rangle}
\ge\frac{2}{\max_j\lambda_j}e^{K\langle U,hn\rangle}.
\]

At the limit, \(\sum_j\lambda_j y_j=0\) implies \(\lambda_i\le1-\lambda_i\) by the triangle inequality. The inequality is strict since the other two limiting vectors are distinct and noncollinear. The hard energy therefore has lower limit strictly greater than \(4\) in this case. In particular the combined energy exceeds \(6+4w\) in the limit, while the right-hand side of (1) is at most \(6+4w\) by taking \(a\to\infty\), \(b=a^{-2}\).

\subsection{Control near the square-pyramid limit}\label{control-near-the-square-pyramid-limit}

For type \((2,2,1)\), write the two pairs as \(U\pm u,V\pm v\) and the singleton as \(z\). Then \(U,V=o(1)\) and \(U\perp u\), \(V\perp v\) exactly. Let \(n\) be the unit normal to the span of \(u,v\) pointing toward \(z\), and split vectors into their \(n\) and transverse components. Thus \(z_n\to1\), \(z_T=o(1)\), and \(u,v\) tend to an orthonormal pair. Write \(m=U\cdot V\), \(D=\epsilon-m\ge0\). Averaging the four inequalities \((U\pm u)\cdot(V\pm v)\le\epsilon\) in either sign gives \(|U\cdot v|,|V\cdot u|\le D\). Together with the exact orthogonalities and uniformly conditioned transverse basis this implies \(\|U_T\|,\|V_T\|=O(D)\). Also \(D=o(1)\).

Put \(x=U_n\), \(y=V_n\). The pole inequalities \(U\cdot z,V\cdot z\le\epsilon\) imply

\[
x,y\le O(\epsilon)+o(D).
\]

Since \(x,y=o(1)\), \(xy\ge-o(\epsilon+D)\). Consequently \(m=xy+U_T\cdot V_T\ge-o(\epsilon+D)-O(D^2)\), which gives \(D=O(\epsilon)\) after absorption. We now have \(x,y\le O(\epsilon)\), \(m=O(\epsilon)\), \(xy=O(\epsilon)\) and \(xy\ge-o(\epsilon)\). Each of the four mixed inner products is \(O(\epsilon)\), since they all have upper bound \(\epsilon\) and mean \(m=O(\epsilon)\). Their slow contributions sum to \(4+o(1)\), while their hard contributions sum to at least \(4e^{Km}\) by Jensen.

Define \(a=-p x\) and \(b=-p y\) along the sequence. Their negative parts are \(O(p/K)=o(1)\), their product is bounded, and \(ab\ge-o(1)\). Furthermore

\[
Km=(K/p^2)ab+O(K\epsilon^2),\qquad
pU\cdot z=-a z_n+O(p\epsilon),\quad pV\cdot z=-b z_n+O(p\epsilon).
\]

If \(a\to a_0\) and \(b\to b_0\) are finite, Jensen on each pole pair gives a slow contribution of at least \(2e^{-a_0}+2e^{-b_0}\) in addition to the four mixed terms. The hard mixed lower bound yields \(4w e^{ca_0b_0}\). If one depth tends to infinity, the other tends to zero, \(Km\ge-o(1)\), and the limiting energy is at least \(6+4w\). These two cases give the lower bound along subsequences of every bounded-energy sequence.

\subsection{Recovery and strict separation}\label{recovery-and-strict-separation}

For prescribed finite \(a,b\ge0\), set \(\delta=\sqrt p/K\), \(\xi=a/p+\delta\), \(\eta=b/p+\delta\). Use the north pole and two azimuthally opposite pairs at respective vertical coordinates \(-\xi,-\eta\), with their horizontal directions mutually orthogonal. The four mixed correlations are \(\xi\eta\), the four pole correlations are \(-\xi,-\xi,-\eta,-\eta\), and both opposed-pair correlations tend to \(-1\). One has \(p\delta\to0\), \(K\delta\to\infty\), \(p\xi\eta\to0\) and \(K\xi\eta\to cab\). This gives the upper bound in (1), including when a limiting pole depth vanishes.

For \(2wc\ge1\), use \(e^{cab}-1\ge cab\) and \(1-e^{-a}-e^{-b}<(1-e^{-a})(1-e^{-b})\le ab\). Every finite pair gives strictly greater than \(6+4w\), and the above boundary sequence approaches that value. The triangular bipyramid has six orthogonal pairs and all its other pairs have fixed strictly negative correlations, so its limiting value is \(6+6w\). The square pyramid with base height \(-s\) has four mixed correlations \(s^2\), two opposite correlations \(2s^2-1\) and four pole correlations \(-s\). Any bounded-energy square-pyramid sequence satisfies \(K s^2=O(1)\) and \(-s\le C/K\), hence \(ps\) is bounded with nonnegative limits. Jensen or the exact formula bounds its lower limit by

\[
4+\min_{a\ge0}\left(4e^{-a}+4w e^{ca^2}\right).
\]

This minimum is attained at finite \(a\) and is strictly greater than \(6+4w\) in the specified range. The recovery construction with \(a=b\) shows the bound is exact for the limiting square-pyramid minimum.

\subsection{An interior phase with distinct nonzero depths}\label{an-interior-phase-with-distinct-nonzero-depths}

Take \(c=10\), \(w=1/1000\). In the braced part \(F\) of (1) the trial \(a=1/20,b=4\) gives

\[
F=2e^{-1/20}+2e^{-4}+e^2/250
<40/21+1/25+8/250<2.
\]

The escaping boundary gives \(2+1/250>2\) and configurations with either depth identically zero give at least this boundary value. Each square with \(a=b=s\) has \(F=4e^{-s}+e^{10s^2}/250>2\). For \(s\le2/3\), use \(e^{2/3}<2\). For \(2/3\le s\le4/5\), the bound \(16/9+64/250>2\) follows from \(e^{4/5}<9/4\) and \(e^{40/9}>64\). For \(s\ge4/5\), use \(e^{32/5}>500\). These elementary constants, as well as \(e^4>50\) and \(e^2<8\) used above, follow from Taylor sums. For example, for \(0<x\le2\), truncate after degree eight and bound the positive tail by \((x^9/9!)/(1-x/10)\). For lower bounds truncate after degree twelve. As a result, each minimizing unordered depth pair in (1) has two finite, positive, unequal entries. The strict separations persist in an open neighborhood of \((c,w)=(10,1/1000)\). For the square lower envelope this follows from continuity of its minimizing value, since its minimizers stay bounded uniformly on compact subsets of positive parameter values. This gives symmetry breaking inside the finite limiting parameter space.

\subsection{A one-dimensional evaluation of the limiting functional}\label{a-one-dimensional-evaluation-of-the-limiting-functional}

For fixed \(u=ab>0\), the minimum of \(e^{-a}+e^{-b}\) at fixed \(u\) equals \(2e^{-\sqrt u}\) if \(u\ge1\). If \(0<u<1\) it is attained by a unique unordered asymmetric pair,

\[
a=\frac{x e^{-x}}{\sinh x},\qquad b=\frac{x e^x}{\sinh x},
\qquad \frac{x}{\sinh x}=\sqrt u,\quad x>0.
\]

Write \(a=\sqrt u e^{-v}, b=\sqrt u e^v\) with \(v\ge0\) after exchanging the depths. The derivative of \(e^{-a}+e^{-b}\) is \(ae^{-a}-be^{-b}\) and is positive for sufficiently large \(v\). A positive critical point satisfies \(b-a=\log(b/a)=2v\), giving the displayed formula with \(x=v\). Since \(x/\sinh x\) decreases from one to zero, the derivative has no positive zero for \(u\ge1\) and exactly one for \(0<u<1\). In the latter case the second derivative at zero, \(2\sqrt u(\sqrt u-1)e^{-\sqrt u}\), is negative, so the unique positive critical point is the minimum.

At \(u=0\) the infimum is one. Denote the fixed-product infimum by \(Q(u)\). Then (1) equals \(4+\inf_{u\ge0}\{2Q(u)+4w e^{cu}\}\). The plateau occurs for \(w\ge w_*(c)\), where \(w_*(c)=\sup_{u>0}(1-Q(u))/(2(e^{cu}-1))\).

\subsection{Subcritical and supercritical regimes}\label{subcritical-and-supercritical-regimes}

If \(K/p^2\to\infty\), the preceding geometry at \(\epsilon=C/K\) still applies. In the \((2,3)\) case six slow terms tend to one and the hard lower limit exceeds four. In the \((2,2,1)\) case the four mixed terms tend to one at the slow scale. Since \(|xy|=O(1/K)\), at least one absolute normal component, say \(|x|\), is \(O(1/\sqrt K)\). Its two pole products are individually bounded above by \(\epsilon\). Their mean is \(U\cdot z=O(1/\sqrt K)\), so each is at least \(-O(1/\sqrt K)\). These two slow terms also tend to one. The hard energy is at least \(4-o(1)\) by Jensen on the four mixed products and \(Km\ge-o(1)\). This proves the global lower bound \(6+4w\). For recovery take depths \(\eta=p^{-1/2}\) and \(\xi=p^{1/4}/K\). Both hard pole terms at each depth vanish, \(K\xi\eta\to0\), \(p\xi\to0\) and \(p\eta\to\infty\). Substitution gives equality in the limit. For any square with bounded energy its common depth is \(O(1/\sqrt K)\), forcing four slow pole terms. Its cost is at least \(8+4w-o(1)\) and depths \(K^{-3/4}\) attain this limit. The bipyramid costs \(6+6w+o(1)\).

Equality excludes type \((2,3)\) by its strict hard lower bound. In type \((2,2,1)\) the four hard mixed terms have sum at least \(4-o(1)\) and their mean exponent has lower limit at least zero. Since all other costs are nonnegative, equality requires their sum to tend to four. Strict convexity then gives \(K g_{ij}\to0\) on each mixed link: along a further subsequence the four exponents are bounded and their average tends to zero. The other hard terms vanish. At the slow scale one pole pair has both scaled products tending to zero as shown above. Both slow terms for the second pole pair must vanish to attain the total six. The statements about the two pairs allow relabeling and passage to a subsequence.

If \(K/p^2\to0\), apply the compactness argument to each energy \(E_t\) with \(\epsilon=C/t\), first at \(t=p\) and then at \(t=K\). In type \((2,3)\) the six mixed terms have lower limit greater than four by the barycentric estimate. In type \((2,2,1)\) the four core terms sum to at least \(4e^{tm}\ge4-o(1)\). For the upper bound choose the square depth \(s=(p\sqrt K)^{-1/2}\). Then \(ps\to\infty\), \(Ks\to\infty\) and \(Ks^2\to0\). The square has limiting cost \(4+4w\).

For the soft band in the main paper, for each configuration the six selected correlations are bounded below by \(-O(1/\sqrt K)\) and above by \(C/K\) after a subsequence. They contribute \(1+o(1)\) uniformly in the slow exponent. In the recovery configuration use \(\eta=a_K^{-1/2}\) and \(\xi=a_K^{1/4}/K\). Then \(K\xi\eta\to0\), \(a_K\eta\to\infty\) and \(b_K\xi\to0\). All ten terms have the required uniform limits across the band. Integrating against the positive mixing measure gives the claimed \(6m+4w\).

\subsection{Substituting the kernels}\label{substituting-the-kernels}

The same limit holds if either exponential \(e^{tg}\) is replaced with \((1-g)^{-t}\) or \((1+g)^t\), using the extended value \(+\infty\) at \(g=1\) for the Riesz kernel. An energy bound still gives \(g\le C/t\). Along any subsequence with \(tg\) finite the logarithmic expansion gives the same limit as the exponential. When \(tg\to-\infty\), all three kernels vanish, using \(\log(1+g)\le g\) and \(-\log(1-g)\le g/2\) for \(-1\le g\le0\). Since each configuration has only ten pairs, the replacements preserve all lower bounds and all recovery energies. The polynomial interpretation applies for integer \(t\).

\section{Appendix B. The equal-weight transition}\label{appendix-b}

Let \(p\to\infty\), \(K/p^2\to c>0\), and count unordered pairs of five points on the unit sphere. Give both pair energies \(\sum_{i<j}\exp(p\,x_i\cdot x_j)\) and \(\sum_{i<j}\exp(K\,x_i\cdot x_j)\) weight one. The critical-scale theorem expresses the limiting minimum as

\[
G(c)=4+\inf_{a,b\ge0}\{2e^{-a}+2e^{-b}+4e^{cab}\}.
\]

The variables \(a,b\) give the two depths below the equator, scaled by \(p\). Their equality describes a square pyramid in the recovery construction. \hyperref[appendix-a]{Appendix A}

\subsection{Theorem 3 (equal-weight transition)}\label{theorem-3-equal-weight-transition}

Write \(J(c)=4+\min_{s\ge0}(4e^{-s}+4e^{cs^2})\) for the limiting minimum among square pyramids. Then \(G(c)=\min\{J(c),10\}\) for every \(c>0\). There is a unique transition at \(c_*=0.12773630123518\ldots\). The finite-depth minimizer below \(c_*\) is the unique equal-depth pair. Above \(c_*\), minimizing sequences escape with one depth tending to infinity, the other tending to zero, and their product tending to zero, after ordering the depths. At \(c_*\) the unique finite equal-depth pair attains the minimum, and escaping sequences can approach the same value. The left derivative of \(G\) at \(c_*\) is approximately \(5.7294\) and its right derivative is zero.

\subsection{Reduction to the square and the escaping branch}\label{reduction-to-the-square-and-the-escaping-branch}

Use the \hyperref[a-one-dimensional-evaluation-of-the-limiting-functional]{fixed-product reduction in Appendix A}, with \(u=ab\) and fixed-product infimum \(Q(u)\). For \(0<u<1\), at the unequal minimizing pair,

\[
Q'(u)=-e^{-a}/b,\qquad
\frac{d}{du}\log(-Q'(u))=\frac{1-u}{u(a+b-2)}>\frac12.
\]

For the first identity use \(ae^{-a}=be^{-b}\) and differentiate \(u=ab\). Differentiating the same stationarity equation gives \(db/da=b(1-a)/(a(1-b))\), which yields the second identity. For the strict bound, the hyperbolic parametrization gives \(a+b=2x\coth x>2\) and reduces the claim to \((\sinh x/x)^3>\cosh x\). The derivative of \(3\log(\sinh x/x)-\log\cosh x\) has the sign of \(H(x)=x(3+2\sinh^2x)-3\sinh x\cosh x\). Here \(H(0)=0\) and \(H'(x)=4\sinh x(x\cosh x-\sinh x)>0\) for \(x>0\).

When \(c\le1/2\), \(-Q'(u)e^{-cu}\) is strictly increasing on \((0,1)\). The derivative of \(2Q(u)+4e^{cu}\) has the sign of \(2c-[-Q'(u)e^{-cu}]\). Any interior stationary point on this interval is therefore a strict maximum. The infimum comes from the endpoint \(u=0\) or from \(u\ge1\), where the pair is equal. It follows that \(G(c)=\min\{J(c),10\}\).

When \(c\ge1/2\), every finite pair satisfies

\[
1-e^{-a}-e^{-b}<(1-e^{-a})(1-e^{-b})
\le ab \le 2(e^{cab}-1).
\]

Consequently every finite pair has energy strictly above ten. Sending \(a\to\infty\) with \(b=a^{-2}\) yields ten in the limit. This proves the formula for the remaining parameter range.

\subsection{The crossing and its slopes}\label{the-crossing-and-its-slopes}

The square objective is strictly convex in \(s\), has negative derivative at zero and diverges as \(s\to\infty\). The unique minimizer \(s(c)>0\) depends smoothly on \(c\), and

\[
J'(c)=4s(c)^2e^{c s(c)^2}>0.
\]

The trial \(s=c^{-1/4}\) and the constant lower bound eight give \(J(c)\to8\) as \(c\downarrow0\). The strict inequality above, together with attainment of the square minimum, gives \(J(1/2)>10\). Hence \(J\) crosses ten exactly once.

At the crossing set \(q=e^{-s}\) and \(v=e^{cs^2}\). Equality of energies and stationarity give \(v+q=3/2\) and \(2cs v=q\). Thus

\[
2(3/2-q)\log(3/2-q)+q\log q=0,\qquad
c_*=\frac{q}{-2\log q\,(3/2-q)}.
\]

On \(0<q<1/2\) the left side has derivative \(\log(q/(3/2-q)^2)-1<0\), positive limit at zero, and negative value at \(1/2\). Its zero is unique. It lies below \(1/3\), since \((7/6)^7<3\), so the square depth is \(s(c_*)>\log 3>1\). Numerically,

\[
q=0.33063196894\ldots,\qquad s(c_*)=1.10674939850\ldots.
\]

One can enclose the zero between \(0.33063196\) and \(0.33063198\), yielding \(0.12773629<c_*<0.12773632\). For example, in each logarithm write \(z=(y-1)/(y+1)\) and use \(2\sum_{j=0}^{23}z^{2j+1}/(2j+1)\) with absolute error at most \(2|z|^{49}/(49(1-z^2))\). The left slope is \(4s(c_*)^2(3/2-q)>0\). The plateau gives the zero right slope.

Finally, in a sequence escaping every compact subset with bounded energy, the products \(ab\) stay bounded. One depth diverges and the other tends to zero along an ordered subsequence. Its limiting energy is at least ten; equality forces \(ab\to0\) and this condition suffices. At the transition the only finite minimizer comes from the strictly convex square objective. Below the transition the escape is too expensive. Above it there is no finite minimizer, since the square objective stays strictly above ten and the unequal branch has no additional minimum.

\end{document}